\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,xcolor,fancyhdr,booktabs,graphicx}
\usepackage[margin=1in,headheight=15pt]{geometry}
\definecolor{blueink}{HTML}{154C61}
\usepackage[colorlinks=true,allcolors=blueink]{hyperref}
\newtheorem{theorem}{Theorem}\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\ax}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\abs}[1]{\lvert #1\rvert}\newcommand{\Z}{\mathbb Z}\newcommand{\R}{\mathbb R}\newcommand{\Q}{\mathbb Q}\newcommand{\HH}{\mathbb H}
\newcommand{\norm}[1]{\lVert #1\rVert}\newcommand{\ap}{\alpha_\parallel}\newcommand{\M}{\mathcal M}
\newcommand{\KK}{\mathrm{KK}}\newcommand{\ad}{\operatorname{Ad}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\newcommand{\hyp}[1]{\textup{(\textsf{#1})}}
\newcommand{\SL}{\mathrm{SL}}
\title{\color{blueink}\bfseries Failure and Recovery of Tower Alignment\\ in Maximal Supergravity}
\author{Christopher D. Long}
\date{28 December 2026}
\hypersetup{pdftitle={Failure and Recovery of Tower Alignment in Maximal Supergravity},pdfauthor={Christopher D. Long}}
\begin{document}\maketitle\thispagestyle{fancy}
\begin{abstract}
Etheredge's Tower Alignment Conjecture asks for a fixed tower of particles whose mass decays at logarithmic rate at least $1/\sqrt{d-2}$ along each geodesic escaping to infinite distance. We distinguish escape from eventual distance minimization. In nine-dimensional maximal supergravity, the exact fraction of directions at each point with no aligned BPS tower is $7\sqrt{2}/16$. The strong two-ray conjecture fails for geometric reasons alone. In dimensions four through eight, assuming a positive lower bound for tower scales on each compact set, we construct divergent geodesics on which no tower has any positive eventual exponential decay rate in arclength. The construction alternates cusp excursions in two modular surfaces. We also give periodic winding examples with prescribed linear escape, stating the extra spectral input needed for neutral towers. For eventually minimizing rays in dimensions four through nine, we apply the parabolic decay formula of Baines et al. to exhibit a fixed half-BPS tower with constant rate at least $1/\sqrt{d-2}$ along the entire ray.
\end{abstract}
{\small\noindent\textit{2020 Mathematics Subject Classification.} Primary 83E50. Secondary 53C22, 37D40.\par}

\section{What alignment measures}
Let $\gamma$ be a unit-speed geodesic in a moduli space $\M$ with dualities divided out. We use the orbifold convention, projecting a geodesic from the symmetric space. Set
\[
 D(s)=d_{\M}(\gamma(0),\gamma(s)),\qquad
 a_d=(d-2)^{-1/2},\qquad \ap=-\frac{d}{ds}\log m(\gamma(s)).
\]
In the published version of Etheredge \cite[Definition 3]{eth}, a ray goes to infinite distance precisely when $D(s)\to\infty$. Call such a ray \emph{divergent}. An \emph{eventually minimizing} ray realizes the distance between any two points on some tail. Then $D(s)=s+O(1)$. A divergent ray can wind indefinitely and fail to minimize on any tail.

The Tower Alignment Conjecture \cite[(4.2)]{eth} asks for one tower with $\ap\ge a_d$ along the whole divergent ray. The weak version \cite[(4.1)]{eth} asks for one on a tail. We transport the tower on a fixed lift. Relabeling charges by duality in different charts preserves the tower, whereas minimizing over charges afresh can change it. Use masses in Planck units, with a fixed normalization per tower, for example the mass of its first massive level. An estimate for the mass of a fixed level transfers to a tower scale comparable to that mass up to constant factors. For a positive scale with locally absolutely continuous logarithm, even an almost-everywhere bound $\ap\ge a>0$ on a tail implies
\begin{equation}\label{integrate}
                m(\gamma(s))\le C e^{-as}.
\end{equation}
For positive alignment results the mass functions below are smooth on a lift.

\paragraph{Inputs and scope.}
We use the standard toroidal maximal theories, their integral duality groups, charge lattices, supersymmetry bound and half-BPS Kaluza--Klein (KK) towers \cite{fm,eth,bcfgw}. We state further assumptions on the spectrum separately. In each case the family of scales being tested is invariant under duality. The following two hypotheses concern distinct constructions.
\begin{itemize}
\item \hyp{A} At the return times $s_j$ specified in the theorem, every additional tower under consideration satisfies
\[
             \liminf_{j\to\infty}\frac{1}{s_j}
             \log\frac{m(\gamma(s_j))}{M_{\rm ref}(s_j)}\ \ge\ 0 .
\]
Here $M_{\rm ref}$ is the KK scale of the decompactifying theory or the weak-coupling string scale as indicated. This allows subexponential corrections. It is only needed for sectors without an independent lower bound.
\item \hyp{K} On each compact subset of $\M$ the infimum $\mu$ of the positive tower scales is bounded below by a positive constant, uniform over the family. No bound on its dependence on the compact set is prescribed.
\end{itemize}
We do not derive either assumption for the full neutral spectrum from supersymmetry. In particular, \hyp{K} is stronger than pointwise positivity. An arbitrary rescaling of each tower by a different small constant may destroy it. A compact gap for actual positive particle masses suffices when those masses define the scales.

\paragraph{Nine dimensions.}
For M-theory on $T^2$ take $\M=\R\times\SL(2,\Z)\backslash\HH$, with metric $dx^2+\tfrac12 ds_{\HH}^2$ and increasing $x$ for increasing area. Writing $x=3U/\sqrt{14}$ in \cite[(6.4),(6.6)]{eth}, the BPS mass for momentum $(p,q)$ and M2 wrapping $w$ is
\begin{equation}\label{mass}
 m_{p,q,w}=c_1 e^{-3x/\sqrt{14}}\frac{\abs{p+q\tau}}{\sqrt{\tau_2}}
                  +c_2\abs{w}e^{\sqrt{8/7}\,x},\qquad c_1,c_2>0 .
\end{equation}
It is also the supersymmetry lower bound at those charges. Put $c=\dot x$ and $u=\sqrt{1-c^2}$. For $u>0$ let $\xi\in\R\cup\{\infty\}$ be the forward endpoint of the lifted shape. The list in \cite[\S6.1, (6.5)]{eth} omits irrational endpoints with $c\ne0$, although $D(s)\ge |c|s$.

\begin{theorem}\label{nine}
For $d=9$ the following classification holds.
\begin{enumerate}
\item Constant shape or $\xi\in\Q\cup\{\infty\}$ gives an aligned half-BPS tower.
\item For irrational $\xi$ the ray is divergent precisely when $c\ne0$. On these divergent rays a BPS tower is aligned if and only if
\[
       c\le -1/\sqrt8 \qquad\text{or}\qquad c\ge 5\sqrt2/8 .
\]
In the intervening open interval no tower with a fixed nonzero particle charge at a fixed level is even eventually aligned.
\item For irrational $\xi$ and $-1/\sqrt8<c<\sqrt2/3$, $c\ne0$, assume \hyp{A} for neutral towers on compact shape returns with $M_{\rm ref}$ the KK scale of eleven-dimensional supergravity for $c>0$ or of type IIB for $c<0$. Then no tower is eventually aligned.
\end{enumerate}
\end{theorem}

Under normalized angular measure on the unit tangent sphere, $c$ is uniform on $[-1,1]$. Rational endpoints and $c=0$ have measure zero. Push the measure forward at orbifold points. Thus the BPS failure fraction is exactly $7\sqrt2/16\simeq61.87\%$. With \hyp{A} as in part (3) the all-tower failure fraction is \emph{at least} $7\sqrt2/24\simeq41.25\%$. The neutral question on $[\sqrt2/3,5\sqrt2/8)$ is left open by this comparison.

\begin{theorem}\label{low}
Let $4\le d\le8$ and $0<c<1$. In maximal supergravity there are divergent geodesics with $D(s)=cs+O(1)$ on which no charged tower is eventually aligned. Under \hyp{A} for neutral towers at full circuits with $M_{\rm ref}=M_s$, the string scale, no tower is eventually aligned. The same distance and all-tower conclusions hold for heterotic strings on $T^k$, $1\le k\le5$, $d=10-k$, under \hyp{A} for the spectrum beyond the perturbative comparison at the repeated phase.
\end{theorem}

\begin{theorem}\label{edm}
For $4\le d\le9$ in maximal supergravity, every eventually minimizing ray admits a fixed half-BPS tower with constant $\ap\ge a_d$ along the entire ray, including the initial segment.
\end{theorem}

This is a specialization of the parabolic decay argument of \cite[(5.11)--(5.12)]{bcfgw}. We give the integral choice of a KK tower and the sharp chamber calculation. Theorem~\ref{low} shows why a lower speed bound $D(s)\ge c s-O(1)$ with $c<1$ does not suffice even for charged alignment. The distance conjecture compares masses with $D(s)$, so a failure of alignment in $s$ need not contradict it.

\begin{theorem}\label{slow}
For $4\le d\le8$ in maximal supergravity, under \hyp{K} there is a divergent ray in the regular locus with $D(s)=o(s)$ and
\[
                \lim_{s\to\infty}\frac{\log^+(1/\mu(\gamma(s)))}{s}=0,
                \qquad \log^+ y=\max(0,\log y).
\]
Consequently no tower in the family is eventually aligned at \emph{any} positive constant rate. The ray may depend on the family.
\end{theorem}

\begin{theorem}\label{strong}
The Strong Tower Alignment Conjecture of \cite[\S4, pp.~14--15]{eth}, using its Definition 4, fails in nine dimensions even for a minimizing first ray, independently of the spectrum.
\end{theorem}
\begin{proof}
Definition 4 requires the distance from each late point of either ray to the other ray to tend to zero. Take $\gamma_1(s)=(s,z_0)$ with $z_0$ a regular point of the modular surface. A ray with the same limit must have shape tending to $z_0$ by projection. Its shape is a constant-speed geodesic. If the speed is positive, its tail cannot stay in an embedded ball about $z_0$, since that tail lifts into a bounded hyperbolic ball. Its shape must therefore be constantly $z_0$. No such second ray passes through a point of different shape. This already violates the geometric requirement in the strong conjecture. Equivalence by bounded distance would identify parallel volume rays and would change this argument.
\end{proof}

\section{Fixed charges in nine dimensions}
\begin{proof}[Proof of Theorem~\ref{nine}]
Put $A=3/\sqrt{14}$, $B=1/\sqrt2$, $W=\sqrt{8/7}$. Constant shape gives rate $A$ for KK momentum if $c=1$ and $W$ for wrapping if $c=-1$. Otherwise the shape moves at hyperbolic speed $\sqrt2 u$. By an integral change of chart we may take both endpoints $\xi,\eta$ finite, with $\eta$ the backward one. For $\ell=\ell_0+\sqrt2 us$, the semicircle has
\[
  \tau_1=\frac{\xi e^\ell+\eta e^{-\ell}}{e^\ell+e^{-\ell}},\qquad
  \tau_2=\frac{|\xi-\eta|}{e^\ell+e^{-\ell}}.
\]
For nonzero momentum put $P=(p+q\xi)^2$, $Q=(p+q\eta)^2$. Substitution and differentiation give
\begin{equation}\label{rate}
 \frac{|p+q\tau|^2}{\tau_2}=\frac{Pe^\ell+Qe^{-\ell}}{|\xi-\eta|},
 \qquad \alpha_{\KK}=Ac-Bu\,\frac{Pe^\ell-Qe^{-\ell}}{Pe^\ell+Qe^{-\ell}} .
\end{equation}
For $P>0$ the rate is nonincreasing with limit $Ac-Bu$, since the derivative of the fraction in $\ell$ is $4PQ/(Pe^\ell+Qe^{-\ell})^2$. For $P=0$ it equals $Ac+Bu$ everywhere. At a rational forward endpoint one can arrange $P=0$. At infinity use $q=0$ in the vertical chart. The inequality $3c+\sqrt7 u\ge\sqrt2$ holds precisely for $c\ge-1/\sqrt8$. Wrapping has rate $-Wc$ and covers $c\le-1/\sqrt8$.

For irrational $\xi$ all nonzero KK momenta have $P>0$. The inequality $3c-\sqrt7 u\ge\sqrt2$ requires $3c\ge\sqrt2$ and, after squaring, gives $c\ge5\sqrt2/8$. The endpoint is included by monotonicity. In the complementary open interval between the wrapping and KK thresholds, every nonzero term of \eqref{mass} divided by $e^{-a_9 s}$ tends to infinity. The same is true for their sum and any mass above it. This contradicts \eqref{integrate} for a fixed charged level.

For irrational $\xi$ the shape returns to a compact core at unbounded times $s_j$. Otherwise its lift would eventually stay in one of the pairwise disjoint open horoballs covering a sufficiently high cusp neighborhood. The only ideal point of that horoball is rational. These returns exclude divergence for $c=0$, and $D(s)\ge |c|s$ deals with $c\ne0$. Rational cusps with $c=0$ diverge by the vertical description.

At the returns the reduced shape stays bounded. For $c>0$ the large torus has KK scale $\asymp e^{-Ac s_j}$. For $c<0$ the large IIB circle has momentum scale $\asymp e^{-W|c|s_j}$ from M2 wrapping. The respective exponents are strictly below $a_9$ for $0<c<\sqrt2/3$ and $-1/\sqrt8<c<0$. Thus \hyp{A} contradicts \eqref{integrate} also for neutral towers. No choice of a uniform onset time across towers is needed.
\end{proof}

\paragraph{An explicit orbit.}
The matrix $\left(\begin{smallmatrix}2&1\\1&1\end{smallmatrix}\right)$ has endpoints $\varphi=(1+\sqrt5)/2$ and $\varphi'=(1-\sqrt5)/2$ and translation length $4\log\varphi$ in $\HH$. By \eqref{rate},
\begin{equation}\label{gold}
 \frac{|p+q\tau|^2}{\tau_2}
 \ge\frac{2|p^2+pq-q^2|}{\sqrt5}\ge\frac2{\sqrt5}
 \qquad ((p,q)\ne(0,0)).
\end{equation}
The lightest KK mass is $e^{-Acs}$ times a bounded positive periodic factor. A vector with $|p^2+pq-q^2|\ge2$ cannot minimize, since the unit vectors in the quadratic order with $p+q\varphi=\varphi^{-k}$, $k\in\Z$, give a squared shape factor $(2/\sqrt5)\cosh(\ell-2k\log\varphi)$ with minimum over $k$ at most one. All units are $\pm\varphi^k$ (multiply into $[1,\varphi)$ and use the integral trace and norm). Since $\tanh(\log\varphi)=1/\sqrt5$, at $c=0.3$ the left derivative of the logarithmic envelope at a switch is $-0.9/\sqrt{14}+\sqrt{0.91/10}>0$.
\begin{figure}[ht]\centering
\includegraphics[width=.87\linewidth]{tower-alignment-figure}
\caption{The golden orbit at $c=0.3$. Each fixed nonzero KK charge eventually becomes heavy. The minimum oscillates about a decreasing trend. It changes charge repeatedly and decays too slowly in arclength.}\label{fig}
\end{figure}

This particular axis meets the elliptic point $i$. For an example avoiding both elliptic orbits in the modular surface take $\left(\begin{smallmatrix}9&-1\\1&0\end{smallmatrix}\right)$. Its axis has integral form $X^2-9XY+Y^2$ of discriminant $77$. After modular substitution a form with coefficients $(a,b,c')$ passing through $i$ or $e^{2\pi i/3}$ would have $c'=-a$ or $c'=b/2-a$, respectively. Thus $77=b^2+4a^2$ or $77=(b-a)^2+3a^2$. Both are impossible since $-1,-3$ are nonsquares modulo $11$ and $11^2\nmid77$.

\section{Particle charges and shortest rays}
For $4\le d\le8$ use $n=11-d$ and $\M=\Gamma\backslash G/K$ for the split group $E_{n(n)}$ with the full integral Chevalley group in the charge convention of \cite[\S4.2.3]{bcfgw}. Use the simply connected algebraic form for the representations and ignore central kernels on the symmetric space. Roots have squared length two. The particle representation $V$ has highest weight $\Lambda$ and an invariant integral lattice $L$ under $\Gamma$. Use a Cartan-compatible Euclidean norm on $V$, so $K$ acts orthogonally and the noncompact part $\mathfrak p$ acts by self-adjoint operators.

\paragraph{Physical inputs.}
In the maximal theories the dressed particle charges are the components of the supersymmetry central charge matrices \cite[\S2]{fm}. Positivity bounds the mass below by the largest central charge magnitude. This norm on the dressed charge space dominates a fixed multiple of our Euclidean norm by finite dimensionality. Thus for any charged particle
\begin{equation}\label{bps}
                     m(gK,q)\ge C\norm{g^{-1}q},\qquad 0\ne q\in L.
\end{equation}
We use exact BPS saturation for the standard KK tower and its integral duals. Its highest-weight line has a single $K$-orbit in its projective $G$-orbit. Indeed the standard Borel fixes the line and $G=KB$ by Iwasawa decomposition. Therefore the ratio of the two norms is constant on that cone, and the mass there is proportional to $\norm{g^{-1}q}$. This uses neither a population assertion for arbitrary lattice points nor stability of general non-BPS states.

\begin{lemma}\label{conv}
Along a geodesic, $\log\norm{g(s)^{-1}q}$ is convex for $q\ne0$. In particular for such half-BPS towers an eventual lower bound on $\ap$ holds along the whole ray.
\end{lemma}
\begin{proof}
For $g(s)=g e^{sX}$ with $X\in\mathfrak p$, the squared norm is $\sum_\lambda e^{-2s\lambda}\norm{(g^{-1}q)_\lambda}^2$ in orthogonal eigenspaces. The second derivative of its logarithm is four times the variance of $\lambda$ with the normalized summands as probabilities.
\end{proof}

\paragraph{The chamber calculation.}
Use ordered logarithmic radius velocities $v_1\le\cdots\le v_n$ with $v_1+v_2+v_3\ge0$, and $S=\sum v_i$. Using the metric and chamber of \cite[(4.58)--(4.63)]{bcfgw} and the KK masses, we obtain
\[
 |v|^2=\sum v_i^2+S^2/(d-2),\qquad
 \Lambda(v)=v_n+S/(d-2).
\]
Indeed the latter is the largest-radius KK rate in Planck units. To check dominance, the other KK entries use $v_i$ in place of $v_n$. M2 entries use $-v_i-v_j\le v_3$ for distinct indices. For a wrapped M5, the sum of any five entries is nonnegative since the smallest three sum to at least zero and $v_3\ge0$. For $n=7$ a KK monopole uses $-S-v_i$, which is at most $v_n$ since $S+v_1+v_n\ge0$ by $v_1\ge-2v_3$ and $S\ge4v_3$. Each entry includes the common shift $S/(d-2)$.

The extreme rays, obtained by making all but one chamber inequality tight, are
\[
 (1,\ldots,1),\quad (-2,1,\ldots,1),\quad (-1,-1,2,\ldots,2),\quad
 (0^j,1^{n-j})\quad(3\le j<n).
\]
Here superscripts count repetitions. Substitution gives $\Lambda(v)^2/|v|^2$, respectively,
\[
 \frac{9}{n(d-2)},\quad\frac1{d-2},\quad
 \frac1{d-2}+\frac1{n-1},\quad\frac1{d-2}+\frac1{n-j}.
\]
The second ray is weak string coupling at fixed string-frame radii. Indeed shrinking the M-theory circle as $e^{-2t}$ gives string length proportional to $e^t$ in eleven-dimensional units, the growth of the other radii. Call its unit vector $H_{\rm str}$. The string scale therefore has logarithmic decay rate $a_d$ in unit arclength.
\begin{table}[ht]\centering\small\renewcommand{\arraystretch}{1.2}
\begin{tabular}{cll}\toprule
$d$&$V$&$\Lambda(H_i)^2$ for the fundamental directions $H_i$\\\midrule
$8$&$(\mathbf3,\mathbf2)$ of $SL(3)\times SL(2)$&$\frac16,\ \frac12,\ \frac23$\\
$7$&$\mathbf{10}$ of $SL(5)$&$\frac15,\ \frac9{20},\ \frac8{15},\ \frac65$\\
$6$&$\mathbf{16}$ of $\mathrm{Spin}(5,5)$&$\frac14,\ \frac9{20},\ \frac12,\ \frac34,\ \frac54$\\
$5$&$\mathbf{27}$ of $E_{6(6)}$&$\frac13,\ \frac12,\ \frac8{15},\ \frac23,\ \frac56,\ \frac43$\\
$4$&$\mathbf{56}$ of $E_{7(7)}$&$\frac12,\ \frac9{14},\ \frac23,\ \frac34,\ \frac56,\ 1,\ \frac32$\\\bottomrule
\end{tabular}
\caption{Squared leading rates on the unit chamber rays, in increasing order. Compare the weight-polytope analysis in \cite{bcfgw2}.}\label{tab}
\end{table}

\begin{proof}[Proof of Theorem~\ref{edm}]
First take $d\le8$. By Ji and MacPherson \cite[Theorem 10.18]{jm}, a lift of an eventually minimizing ray has endpoint associated to a rational parabolic $P$. The theorem includes arithmetic groups with torsion. For the product at $d=8$ apply it to each moving factor, since each projection must minimize on the tail. This also permits constant rescalings of the factor metrics.

We can put $P$ in standard position by \emph{integral} duality, as in \cite[(3.22)]{bcfgw}. To see the integral step, refine $P$ to a rational Borel using splitness. Its rational flag extends over $\Z$ by properness of the split flag scheme (extend at every prime and glue by separatedness). The pullback of $G\to G/B$ is a torsor for the standard split Borel. Its torus quotient is trivial by $\operatorname{Pic}(\Z)=0$. After reduction to the unipotent radical, the filtration by root height has vector-group quotients, whose first cohomology vanishes on the affine base. Successive reductions give an integral section. This uses the full integral group and would require reconsideration for a smaller duality group.

In the standard frame the lift is $b e^{sH}K$ for $b\in P$, $|H|=1$ in the closed chamber. In horospherical coordinates the constant Levi component commutes with $H$ and the fixed split component absorbs any time shift. The formula extends back from a tail by geodesic uniqueness upstairs. Choose the primitive KK charge $q_0$ of the largest radius in this frame. Its multiples give half-BPS particles. The Levi preserves the highest $H$-eigenspace and the unipotent radical fixes it, since its roots would raise the eigenvalue beyond the maximum. In particular, even at walls, the calculation of \cite[(5.11)--(5.12)]{bcfgw} gives
\[
 \norm{e^{-sH}b^{-1}q_0}=e^{-s\Lambda(H)}\norm{b^{-1}q_0}.
\]
Transport this tower back by the inverse integral duality. Write $H=\sum t_iH_i$ in unit extreme rays with $t_i\ge0$. Since $\sum t_i\ge |H|=1$, Table~\ref{tab} gives $\Lambda(H)\ge a_d$. Equality requires the string ray, since each other extreme rate is strictly larger.

For $d=9$ the shape must be constant or eventually minimizing. In the latter case it diverges in the modular surface and hence has rational forward endpoint, including infinity. The constant-rate choices in Theorem~\ref{nine}(1) apply also when $c=0$.
\end{proof}

\section{Winding at prescribed escape speed}
\begin{proof}[Proof of Theorem~\ref{low}]
Take type II theory on $T^k$, $k=10-d\ge2$. Keep the other radii fixed in string units and take zero $B$ and Ramond--Ramond fields. Let $\beta$ run at unit speed along the axis of a hyperbolic integral shape transformation of a two-torus of fixed string-frame area, with period $\ell_*$ downstairs. The embedded geometric $\SL(2)$ commutes with $H_{\rm str}$ and is stable under the Cartan involution. Its symmetric space and the orthogonal dilaton line form a totally geodesic product. Indeed their tangent spaces form a Lie triple system by commutation and Cartan stability. Thus
\[
 \gamma(s)=e^{csH_{\rm str}}\beta(us),\qquad u=\sqrt{1-c^2},
\]
is a projected unit-speed geodesic. Here $\beta$ denotes a lift when used upstairs. The integral geometric subgroup acts on the full charge lattice. In particular there is no need to lift every disconnected T-duality transformation to a spin representation.

Let $r(t)=e^{tH_{\rm str}}\beta(0)$. Reducing the shape to one circuit by integral transformations commuting with $H_{\rm str}$ gives $d_{\M}(\gamma(s),r(cs))\le \ell_*$. The radial ray is in the standard rational string direction with constant Levi coordinate. By \cite[Proposition 10.5]{jm} it is eventually minimizing, again factorwise for $d=8$. Since $r(0)=\gamma(0)$ we obtain
\[
                         D(s)=cs+O(1).
\]
This argument treats both distance bounds in the full quotient, even if other dualities give additional shortcuts.

Write $\beta(us)=\delta bK$ with $\delta$ an integral shape transformation and $b$ in a fixed compact set. Using \eqref{bps} and $\Lambda(H_{\rm str})=a_d$, we have
\[
 m_q(\gamma(s))\ge C_1\norm{b^{-1}e^{-csH_{\rm str}}\delta^{-1}q}
 \ge C_2 e^{-a_d cs}\norm{\delta^{-1}q}
 \ge C_3 e^{-a_d cs}\quad (0\ne q\in L),
\]
where $C_i>0$ are independent of $s,q$. At $s_j=j\ell_*/u$ we have $M_s\asymp e^{-a_d c s_j}$. Since $c<1$, the charged bound and \hyp{A} for the remaining towers each contradict \eqref{integrate} at rate $a_d$.

\paragraph{Heterotic theory.}
For $d=10-k\ge5$ take the dilaton line times the Narain quotient for $O(k,k+16)$ \cite{font,bcfgw}. Use the unit weak-coupling direction on the line. In the usual $d$-dimensional dilaton $\Phi$ the line element is $4\,d\Phi^2/(d-2)$ and $M_s\propto e^{2\Phi/(d-2)}$ in Planck units. Thus again $M_s\asymp e^{-a_dcs}$. For $k\ge2$ use the geometric shape axis as above. For $k=1$ the finite-volume real hyperbolic orbifold has a non-elementary lattice and hence a loxodromic element. Project its axis. Here the orbifold convention is important at reflection walls. With bounded Narain distance from the start, the product formula gives $D(s)^2=c^2s^2+O(1)$.

Compactness alone need not give a uniform perturbative gap along a circuit. Massive states can approach zero at an enhancement locus. Instead sample exactly at $s_j=j\ell_*/u$. At this fixed Narain phase modulo duality, bounded tree-level mass in string units bounds both oscillator numbers and $p_L^2+p_R^2$ by \cite[(2.6)--(2.8)]{font}. The latter is a positive definite form on a fixed lattice. Only finitely many such levels and lattice points remain, giving a positive gap above zero. States exactly massless at infinitely many returns do not have a positive logarithmic scale throughout a tail. This proves the contradiction for the perturbative mass formula. For the exact spectrum we require \hyp{A} wherever this lower estimate has not been justified, including any unprotected corrections.
\end{proof}

\paragraph{A general necessary condition.}
Suppose positive tower branches are defined on the whole cover and permuted by duality, with $\log m$ uniformly $B$-Lipschitz, $B>0$, and $\mu>0$ pointwise. Their infimum in logarithms is finite, invariant and $B$-Lipschitz, hence descends with that bound. Along an eventually aligned ray
\[
  \mu(\gamma(0))e^{-BD(s)}\le\mu(\gamma(s))\le Ce^{-a_d s},
  \qquad D(s)\ge a_d s/B-O(1).
\]
One cannot infer this Lipschitz property just from derivatives on branches that can disappear. The next proof needs no gradient bound.

\section{Arbitrarily weak spectral control at infinity}
\begin{proof}[Proof of Theorem~\ref{slow}]
We use the continued-fraction description of divergent trajectories on a product of modular surfaces due to Cheung \cite[\S3]{cheung}. See also \cite{an} for products of homogeneous spaces. Two points require care in this application. Divergence must survive all ambient dualities, and the return schedule must accommodate the unknown gap on each compact set.

\paragraph{Embedding and escape.}
Choose two nonadjacent simple roots of $E_n$, one in each component for $E_3$. In a simply laced system their sum and difference are not roots. The two commuting root $\SL(2)$ groups have integral modular subgroups and are stable under the Cartan involution. The product upstairs is totally geodesic, with each factor metric a constant multiple of the hyperbolic one. We only need a continuous map
\[
 F:Y^2\longrightarrow\M,\qquad Y=\SL(2,\Z)\backslash\HH,
\]
induced by the two root maps. No injectivity or global distance preservation downstairs is assumed.

Take $z_r(t)=x_r+i e^{-t}$, $r=1,2$, for irrational $x_r\in(0,1)$ to be chosen. The projected product trajectory has arclength $s=vt$ for a fixed $v>0$. The squared length of the column $w=(p,q)^{\mathsf T}$ dressed by the inverse upper triangular representative in the $r$th factor is
\[
                  L_{r,t}(p,q)^2=e^t(p-qx_r)^2+e^{-t}q^2 .
\]
If the smaller of the two shortest lengths goes to zero, the image leaves every compact subset of $\M$. Indeed, in either root algebra send $w$ to $ww^{\mathsf T}J$ with $J=\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$. This is a nonzero integral traceless matrix when $w\ne0$, and $h^{\mathsf T}Jh=J$ gives equivariance for conjugation. The differential of the root map takes this matrix into the integral Chevalley Lie lattice, which is preserved by $\ad(\Gamma)$. The other factor centralizes it. The dressed adjoint vector therefore has norm at most a fixed multiple of $L_{r,t}(p,q)^2$. The minimum nonzero adjoint lattice norm in a $K$-invariant metric is bounded below on compact sets, by local boundedness of the dressing map and its inverse. This proves the claim. The quotient metric is proper, so leaving every compact set implies $D(s)\to\infty$.

\paragraph{Alternating returns.}
After the initial convergents, interleave the successive convergents $p_j/q_j$ of the two continued fractions, with even and odd indices belonging to different factors. Require
\[
          T_j=2\log q_j,\qquad g_j=T_{j+1}-T_j>0,\qquad g_j\to\infty .
\]
The next denominator of the \emph{same} factor is $q_{j+2}$. Thus $|q_jx_r-p_j|<1/q_{j+2}$ gives
\begin{equation}\label{cf}
 L_{r,t}(p_j,q_j)^2\le e^{T_j-t}+e^{t-T_{j+2}} .
\end{equation}
For $T_j\le t\le T_{j+1}$ use index $j-1$ on the first half and $j$ on the second. The respective upper bounds are $e^{-g_{j-1}}+e^{-g_j/2}$ and $e^{-g_j/2}+e^{-g_{j+1}}$. Both tend uniformly to zero.

At $t=T_j$ the factor indexed by $j$ is in one fixed compact core $K_0\subset Y$. Indeed $|q|\ge q_j$ gives $L_{r,t}\ge1$. For $0<|q|<q_j$ best approximation gives
\[
        |qx_r-p|\ge |q_{j-2}x_r-p_{j-2}|>1/(q_j+q_{j-2}),
\]
so $L_{r,t}>1/2$. The case $q=0$, $p\ne0$ is immediate. Apply the compactness criterion for unimodular lattices, or reduce to the modular fundamental domain, where the vector $(1,0)$ bounds the height by four.

\paragraph{Choosing the gaps.}
For $m\ge4$ let $K_m$ be the closed hyperbolic $(m+1)$-neighborhood of $K_0$ in $Y$. If $g_j\in[m,m+1]$, then \emph{throughout} $[T_j,T_{j+1}]$ both factors are in $K_m$, one by the left return and the other by the right return. Let $C_m$ be the closed unit neighborhood of $F(K_m^2)$ in $\M$. These compact sets are fixed before choosing any partial quotients. Put
\[
  b_m=\sup_{C_m}\log^+(1/\mu)<\infty,\qquad
  R_m=\sup_{y\in C_m}d_{\M}(o,y)<\infty
\]
for a fixed point $o$. Choose increasing finite thresholds $U_m\to\infty$ with $vU_m\ge m(1+b_m+R_m)$. Once $T_j\ge U_4$, choose $m$ maximal with $U_m\le T_j$ and require $g_j\in[m,m+1]$.

This prescription is recursive. At each step the target for $q_{j+1}$ is
\[
        [q_j e^{m/2},\ q_j e^{(m+1)/2}].
\]
Its length exceeds $q_{j-1}$. The possible denominators $a q_{j-1}+q_{j-3}$, with $a$ a positive integer, meet this interval. Initialize the two fractions with large strictly interleaved denominators by choosing their first partial quotients successively, reaching $U_4$ after a finite prefix. This defines both irrationals. Since the times grow by at least four, $m\to\infty$ and the divergence argument applies. On every such interval,
\[
       \frac{\log^+(1/\mu(\gamma(s)))+d_{\M}(o,\gamma(s))}{s}
                  \le \frac{b_m+R_m}{vT_j}\le \frac1m .
\]
Changing the basepoint costs only a constant. Equation~\eqref{integrate} is impossible for any positive rate.

\paragraph{Avoiding orbifold points.}
Move the initial lift by less than one, keeping its visual endpoint and unit speed. The new lift stays within one, by convexity and boundedness of the distance between asymptotic rays in the symmetric space. It still diverges and obeys the same estimates by the unit neighborhoods in $C_m$. An effective nonidentity stabilizer in the connected group preserves orientation, so its fixed set has codimension at least two. For the fixed visual endpoint the geodesic vector field is smooth, being the negative gradient of a Busemann function. Flowing each such fixed set backwards for all nonnegative times gives a set of measure zero by the dimension bound and Sard's theorem. There are only countably many such fixed sets. Choose the new start outside it.
\end{proof}

\section{Scope and prior work}
The winding obstruction concerns arclength along divergent rays as defined in \cite{eth}. The geometric two-ray obstruction uses vanishing separation in Definition~4 of \cite{eth}. Neither implies a failure of the sharpened distance bound formulated using shortest distance. For the eventually minimizing class, dense directions \cite{bcfgw} and Theorem~\ref{edm} still imply the closed convex hull bound for tower scalar charges. Indeed the corresponding half-BPS gradients have bounded norm by the weight bound on a unit Cartan direction, so the support function extends the lower bound from dense directions by continuity. In dimension nine the same bound follows directly from \eqref{mass}.

The geometry of minimizing rays is due to Ji and MacPherson \cite{jm} and earlier work cited there. Baines et al.\ already transport the fastest dressed charges to general representatives of a rational boundary class \cite[(5.11)--(5.12)]{bcfgw} and analyze the rate polytopes \cite{bcfgw2}. We use these facts to formulate the corrected single-ray statement with an integral half-BPS tower. Cheung's product criterion \cite{cheung} supplies the divergence mechanism in Theorem~\ref{slow}. Our application chooses the gaps from compact spectral bounds and checks escape in the full duality quotient. The other main conclusions are the nine-dimensional angular classification, the prescribed-speed winding examples and the geometric failure of the strong formulation.

\paragraph{Reproducibility and provenance.}
The \href{https://github.com/long-mathematics/swampland-conjectures/tree/eef26526195668aa461ef543ee82d396b123d9e5/research/d07}{verification programs and audit} record the computational checks and the scope of the hypotheses. Claude (Anthropic) produced the initial draft and program. OpenAI Codex audited and revised the argument, added the two-ray and compact-gap results, and extended the checks. The text is primarily AI-generated. No part of the proof has been checked and understood by a human.

\end{document}